\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Rt}{\widetilde{R}}
\newcommand{\bR}{\underline{R}}
\newcommand{\cT}{\mathcal T}
\newcommand{\fS}{\mathfrak S}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\Mult}{\mathrm{Mult}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sa}{\mathsf a}\newcommand{\sbb}{\mathsf b}\newcommand{\scc}{\mathsf c}\newcommand{\se}{\mathsf e}
\newcommand{\sU}{\mathsf U}\newcommand{\sV}{\mathsf V}\newcommand{\sW}{\mathsf W'}
\title[A chain inequality and the $3\times3\times3$ tensors of asymptotic rank three]{A chain inequality in the asymptotic spectrum of tensors,\\ upper triangular $2\times2$ matrices,\\ and the $3\times3\times3$ tensors of asymptotic rank three}
\author{Dev Pratap Singh}
\date{31 December 2026}


\begin{document}
\begin{abstract}
We prove an inequality, valid at every point of Strassen's asymptotic spectrum over every field, for
sums of four tensor blocks whose pattern of shared legs is a path with three different shared legs,
or a star (more generally, for block patterns satisfying two combinatorial hypotheses); it extends
the superadditivity of spectral points on partial direct sums and its proof uses only that lemma. Consequences: the
structure tensor $U_2$ of the algebra of upper triangular $2\times2$ matrices satisfies
$\Rt(U_2)\ge(2+2^{3/\omega})^{\omega/3}$, which is $3.0998\ldots$ when $\omega\ge 9/4$; the tensor
$e_{000}+e_{111}+e_{222}+e_{012}$ has asymptotic rank at least $3.1497$ when $\omega\ge9/4$; and,
when $\omega\ge 9/4$, a complex $3\times3\times3$ tensor has asymptotic rank at most three if and only
if its border rank is at most three, every other such tensor having asymptotic rank at least
$3.0998$. We take the announced value $\omega=9/4$ as an input and state for each result the
inequality on $\omega$ that it uses.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Setting}
Let $F$ be a field. All tensors are three-way tensors $T\in V_1\otimes V_2\otimes V_3$ over $F$ with
finite-dimensional $V_i$ (the \emph{legs}). Tensor rank is $R$, border rank is $\bR$, and
$\Rt(T)=\lim_n R(T^{\otimes n})^{1/n}$ is the asymptotic rank. The exponent of matrix multiplication
over $F$ is $\omega=\omega_F$, so that $\Rt(\langle n,n,n\rangle)=n^{\omega}$. Strassen's asymptotic
rank conjecture \cite{Str94} (in its extended form, see \cite[Problem~15.5]{BCS}) asserts
$\Rt(T)=n$ for every concise $T\in (F^n)^{\otimes3}$; it implies $\omega=2$. The preprints \cite{O1} and \cite{ABZ} prove $\omega_F\le 9/4$ (the latter over every field), and
\cite{O2} announces the matching lower bound $\omega_F\ge9/4$ over every field. We do not re-examine
those proofs. Each statement below says which inequality on $\omega$ it uses; statements that mention
no hypothesis on $\omega$ are unconditional.

\emph{What the results rest on.} Every result uses \cite[Lemma~4.6]{ABZ}, from a preprint that has not
yet been refereed. Every numerical bound above $3$, and Theorem~\ref{thm:333}, use the lower bound
$\omega\ge9/4$ (or $\omega>2.1507$), which is claimed only in \cite{O2}. Theorem~\ref{thm:333} also
uses our own preprint \cite{S2} (its Lemma~5.1 and Proposition~7.1) and the orbit classification of
\cite{N,DGM}.

\subsection{Results}
Let $U_2$ be the structure tensor of the algebra of upper triangular $2\times 2$ matrices. In the
basis $e_{11},e_{12},e_{22}$ on the two inputs and the dual basis on the output, writing
$(x_1,x_2,x_3)$, $(y_1,y_2,y_3)$, $(z_1,z_2,z_3)$ for these bases,
\begin{equation}\label{eq:U2}
 U_2=x_1y_1z_1+x_1y_2z_2+x_2y_3z_2+x_3y_3z_3 .
\end{equation}
It is a concise $3\times3\times3$ tensor with four terms; over $\C$ it has border rank four and is
the nilpotent form $002+020+101+210$ of Nurmiev's classification up to permutations of legs and
labels. Its $n$th tensor power is the multiplication tensor of the incidence algebra of the Boolean
lattice of subsets of an $n$-set. That the asymptotic rank conjecture already fails in the format
$3\times3\times3$ once $\omega\ge 9/4$ is known \cite{T,Wang} (Section~\ref{sec:related}); the
results below concern which tensors of this format violate it, and by how much.

\begin{theorem}\label{thm:U2}
Over every field $F$, with $\omega=\omega_F$,
\[
 \bigl(2+2^{3/\omega}\bigr)^{\omega/3}\ \le\ \Rt(U_2)\ \le\ 2+2^{(\omega-1)/2}.
\]
In particular, if $\omega\ge 9/4$ then $\Rt(U_2)\ge(2+2^{4/3})^{3/4}=3.09986\ldots>3$, and if
$\omega\le 9/4$ then $\Rt(U_2)\le 2+2^{5/8}=3.5422\ldots$ The lower bound exceeds $3$ exactly when
$\omega>\omega_0$, where $\omega_0=2.15060\ldots$ is the root of
$(2+2^{3/\omega})^{\omega/3}=3$. Moreover every $\phi$ in the asymptotic spectrum satisfies
$\log_2\phi(U_2)\ge \tfrac12\bigl(1+\log_2\phi(\langle 2,2,2\rangle)\bigr)$.
\end{theorem}

The last assertion says that the rate of conversion of $U_2$ into square matrix multiplication (in
the sense of \cite{S2}) is at least $\tfrac12+\tfrac1{2\omega}$, which is at least $13/18$ if $\omega\le 9/4$;
the earlier bound was $2/3$, and the upper bound $3/4$ over $\C$ is in \cite{S2}.

\begin{theorem}\label{thm:star}
Let $M=e_{000}+e_{111}+e_{222}+e_{012}$ over a field $F$. If $\omega_F\ge 9/4$ then
$\Rt(M)>3.1497$. Unconditionally $\Rt(M)\le 2+2^{\omega_F/3}$. If $\omega_F\le 9/4$ then every
spectral point satisfies $\log_2\phi(M)\ge 0.7356\,\log_2\phi(\langle2,2,2\rangle)$.
\end{theorem}

\begin{theorem}\label{thm:333}
Let $\omega=\omega_{\C}$ and assume $\omega>\omega_0=2.15060\ldots$, the constant of
Theorem~\ref{thm:U2}. Let $T\in\C^3\otimes\C^3\otimes\C^3$.
\begin{enumerate}
\item If $\bR(T)\le 3$ then $\Rt(T)\le 3$.
\item If $\bR(T)\ge 4$ then $\Rt(T)\ge\min\bigl\{(2+2^{3/\omega})^{\omega/3},\ \mu(\omega),\
3\cdot2^{(\omega-2)/3}\bigr\}>3$, where $\mu(\omega)>3$ is the bound for the tensor $M$ of
Theorem~\ref{thm:star} given by \eqref{eq:rankbound}.
\end{enumerate}
Consequently a concise $3\times 3\times 3$ tensor satisfies $\Rt(T)=3$ if and only if $\bR(T)=3$, and
the set $\{T:\Rt(T)\le 3\}$ is the third secant variety of the Segre variety.
\end{theorem}
\begin{corollary}\label{cor:gap}
If $\omega_{\C}\ge 9/4$, every $T\in\C^3\otimes\C^3\otimes\C^3$ with $\bR(T)\ge4$ has
$\Rt(T)\ge(2+2^{4/3})^{3/4}>3.0998$; no tensor of this format has asymptotic rank in the interval
$(3,\,3.0998)$.
\end{corollary}

Part (1) is trivial; part (2) is the content. Up to permutations of the legs, the concise orbits of
border rank three are those of $\langle 3\rangle$, $\langle1\rangle\oplus W$, the multiplication of
$\C[x]/(x^3)$ and the multiplication of $\C[x,y]/(x,y)^2$ \cite{BL}.

All three theorems follow from one inequality. A \emph{letter structure} is a finite set $\Lambda$
with three partitions $\pi_1,\pi_2,\pi_3$; a tensor has this structure if it is a sum of blocks
$\cT_\ell$, $\ell\in\Lambda$, where leg $i$ is a direct sum of \emph{sectors} indexed by the blocks of
$\pi_i$ and $\cT_\ell$ lies in the sectors containing $\ell$ (Definition~\ref{def:structure}). For a
spectral point $\phi$ let $p_i=\log_2\phi(\langle\text{rank-two pairing on the two legs other than
}i\rangle)$ and put $\theta_i=1-p_i$, $\theta_0=p_1+p_2+p_3-2$.

\begin{theorem}[Chain and star inequality]\label{thm:main-intro}
Let $\fS$ be the chain $\Lambda=\{0,1,2,3\}$, $\pi_1=\{01|2|3\}$, $\pi_2=\{0|1|23\}$,
$\pi_3=\{0|12|3\}$, or the star $\Lambda=\{\sa,\sbb,\scc,\se\}$, $\pi_1=\{\sa\se|\sbb|\scc\}$,
$\pi_2=\{\sbb\se|\sa|\scc\}$, $\pi_3=\{\scc\se|\sa|\sbb\}$, or the restriction of one of them to a
subset of letters. For every field $F$,
every spectral point $\phi$, every tensor $\cT=\sum_\ell\cT_\ell$ with structure $\fS$ and every
probability vector $c$ on $\Lambda$ supported on the nonzero blocks,
\begin{equation}\label{eq:main}
 \log_2\phi(\cT)\ \ge\ \sum_{\ell}c_\ell\log_2\phi(\cT_\ell)
 +\theta_1H_1(c)+\theta_2H_2(c)+\theta_3H_3(c)+\theta_0H(c),
\end{equation}
where $H$ is Shannon entropy in bits, $H_i(c)$ is the entropy of the image of $c$ under
$\Lambda\to\pi_i$, and terms with $c_\ell=0$ are omitted from the sum.
\end{theorem}

Theorem~\ref{thm:main} below is the general statement, for every letter structure satisfying two
combinatorial hypotheses. For letters sharing one sector at a single leg \eqref{eq:main} is the weighted form of
superadditivity on partial direct sums \cite[Lemma~4.6]{ABZ}. When $p_1+p_2+p_3=2$ the right side has
the shape of a support functional, $\sum_i\theta_iH_i$. The new term is $\theta_0H(c)$: the entire
letter entropy is paid at the rate $p_1+p_2+p_3-2$, which is $\omega-2$ at a point maximising
$\phi(\langle 2,2,2\rangle)$.

\subsection{Method}
The proof of \eqref{eq:main} is a comparison argument of the kind used in \cite[Section ``Arithmetic-progression
restrictions and differential comparison'']{O0} for a different class of tensors. One
considers the worst defect $b$ of the claimed inequality over the whole class of tensors with the
given structure; splits off one tensor factor of a type class of $\cT^{\otimes n}$, which is again a
tensor of the class; and compares the entropy lost by revealing the letters one at a time with the
entropy gained when the vector of letter counts is separated. Both are multiples of
$\tfrac12\log_2 n$, and the hypotheses say that the coefficients agree. In \cite{O0} the count vector
is separated by Coppersmith--Winograd hashing. Here every count is visible to two legs, and the
separation needs only \cite[Lemma~4.6]{ABZ}.

\subsection{Related work and what is new}\label{sec:related}
\emph{Upper triangular matrices.} The manuscript \cite{INC} proves, assuming the rectangular
matrix-multiplication exponents, $3\le\Rt_F(U_2)<3.4982$ and lists as its first open question
``Determine whether the unrestricted asymptotic rank of $M_1$ exceeds three'' (there $M_1=U_2$). A
working draft \cite{AC} dated 28 December 2026, marked by its author as open for review, states
that the incidence algebra of a finite poset has asymptotic rank equal to its dimension only for
antichains, and for the two-element chain gives $\Rt(U_2)\ge 3\cdot2^{(2-x)^2/12}=3.0679\ldots$
with $x=\tfrac32\log_23-1$; it assumes the full rectangular exponent formula and uses a refinement of
the shared-leg separation of \cite{Lu}. So the strict inequality $\Rt(U_2)>3$ was claimed before this
paper. Theorem~\ref{thm:U2} differs in the constant ($3.0998$), in the hypothesis (only
$\omega\ge 9/4$, with a closed form in $\omega$), in the pointwise statement at every spectral
point, and in the method. We have not checked the argument of \cite{AC}. The two decompositions of $U_2$ that give
$\phi(U_2)\le\min\{2^{p_1}+2^{p_2},\,2+2^{p_3}\}$, used in our proof of the upper bound of
Theorem~\ref{thm:U2}, are those of \cite{INC} (its threshold compiler with $k=1$); our bound
$2+2^{5/8}=3.5422\ldots$ uses only $\omega\le9/4$ and is weaker than the $3.4982$ of \cite{INC}, which
uses the rectangular exponents. Together with \cite{INC}, $3.0998<\Rt(U_2)<3.4982$ under the
hypotheses of \cite{INC}. In particular, when $\omega\ge9/4$ the tensor rank of multiplication in the
incidence algebra of the Boolean lattice $B_n$, an algebra of dimension $N=3^n$, is at least
$(2+2^{4/3})^{3n/4}>3.09986^{\,n}>N^{1.0298}$.

\emph{Small tensors.} That the small Coppersmith--Winograd tensor $cw_2$, a $3\times3\times3$
tensor, has $\Rt(cw_2)^3\ge\tfrac{27}{4}2^{\omega}$, hence $\Rt(cw_2)>3.178$ when $\omega\ge 9/4$, is
the classical laser bound \cite{CW}; it is recorded after the announcement of $\omega=9/4$ in
\cite[Remark~7.2; Remark~7.3 in the later versions]{T} and in \cite{Weisz}. Wang \cite{Wang} proves
the bound $3\cdot2^{1/12}=3.178\ldots$ for the whole family obtained by gluing three arbitrary
invertible pairings along the support of $W$ (the class of our Lemma~\ref{lem:six}), in particular
for the alternating tensor of the $3\times3$ determinant (our stratum S4), and states that this
refutes the asymptotic rank conjecture in the format $3\times3\times3$. So the failure of the
conjecture in this format is not new here. Our earlier paper \cite{S2} bounds
the matrix-multiplication rate on each of 31 strata covering the concise $3\times3\times3$ tensors
and determines their border ranks; it has no classification by asymptotic rank. The universal bound
$\Rt(T)\le 3^{2/\sqrt3}<3.556$ for all $3\times3\times3$ tensors is in \cite{ACMV}.

\emph{Gaps.} By \cite{CHNVZ} the sublevel sets $\{\Rt\le t\}$ are Zariski closed and the set of
asymptotic ranks of tensors of a fixed format is well ordered; so once one tensor exceeds $3$ there
is a least value above $3$, with no information on its size. Theorem~\ref{thm:333} identifies the
sublevel set at $3$ and gives an explicit lower bound for the gap. Explicit gaps were known for the
asymptotic subrank \cite{GZ}.

\emph{Superadditivity.} The case of any number of blocks sharing one leg is
\cite[Corollary~3.2]{O1}, \cite[Lemma~4.6]{ABZ} and \cite{Li} for spectral points, and
\cite[Lemmas~4.10 and~4.12]{DLSW} for the symmetrised value. Applied to \eqref{eq:U2}, which is a partial direct sum of two
rank-two pairings, it gives $\phi(U_2)\ge(2^{p_1/p_3}+2^{p_2/p_3})^{p_3}$. On the set of price vectors permitted by the
rectangular matrix-multiplication exponents this quantity does not exceed $3$ in a numerical scan (it
equals $3$ at a flattening rank), so we do not see how to obtain $\Rt(U_2)>3$ from the one-shared-leg lemma
alone.

\emph{New here:} Theorem~\ref{thm:main} and its instances for the chain and the star; the lower
bounds of Theorems~\ref{thm:U2} and \ref{thm:star}; the classification of Theorem~\ref{thm:333} and
the gap of Corollary~\ref{cor:gap},
including an explicit degeneration of every generic semisimple $3\times3\times3$ tensor to $U_2$
(Lemma~\ref{lem:S1}).

\section{Preliminaries}\label{sec:prelim}
\subsection{The asymptotic spectrum}
We use the conventions of \cite{ABZ}. A \emph{spectral point} over $F$ is a map $\phi$ from tensors
over $F$ to $\mathbb R_{\ge0}$ that is additive under direct sum, multiplicative under tensor
product, monotone under restriction, and satisfies $\phi(\langle 1\rangle)=1$; $\Delta_F$ is the set
of spectral points \cite[Definition~4.1]{ABZ}. Here $\langle n\rangle$ is the unit tensor and
$\langle n_1,n_2,n_3\rangle=\sum E_{ij}\otimes E_{jk}\otimes E_{ki}$. We write $T\unrhd S$ when $S$ is
a degeneration of $T$. We use the following facts.
\begin{enumerate}
\item[(S1)] $\phi$ is monotone under degeneration; $\phi(\langle n\rangle)=n$; $\phi(T)\ge1$ for
$T\ne0$; and $\phi\circ\pi\in\Delta_F$ for every permutation $\pi$ of the legs
\cite[Lemma~4.3(i),(ii),(iii),(v)]{ABZ}.
\item[(S2)] $\phi(T)\le\Rt(T)$ for every tensor $T$. (For all $n$,
$\phi(T)^n=\phi(T^{\otimes n})\le\phi(\langle R(T^{\otimes n})\rangle)=R(T^{\otimes n})$.)
\item[(S3)] $\max_{\phi\in\Delta_F}\log_2\phi(\langle 2,2,2\rangle)=\omega_F$
\cite[Theorem~4.2]{ABZ}, a theorem of Strassen \cite{Str88}.
\item[(S4)] $\phi(S+T)\le\phi(S)+\phi(T)$ for tensors in the same space, since $S+T$ is a restriction
of $S\oplus T$.
\end{enumerate}
For $i\in\{1,2,3\}$ and $n\ge1$ let $B_i(n)$ be the tensor with a fixed vector on leg $i$ and a
nondegenerate pairing of rank $n$ on the other two legs; thus $B_1(n)\cong\langle1,1,n\rangle$. For
$\phi\in\Delta_F$ put
\[
 p_i=p_i(\phi)=\log_2\phi(B_i(2)),\qquad s=p_1+p_2+p_3,\qquad \theta_i=1-p_i,\qquad\theta_0=s-2 .
\]
Then $0\le p_i\le 1$, $\phi(B_i(n))=n^{p_i}$ and $\phi(\langle n,n,n\rangle)=n^{s}$
\cite[Lemma~4.3(iv)]{ABZ}; so $s\le\omega_F$ and $\theta_0+\theta_1+\theta_2+\theta_3=1$. We write
$P(T)=\log_2\phi(T)$ for $T\neq 0$ when $\phi$ is fixed. All logarithms are to base two, $H$ is
Shannon entropy in bits and $h(t)=H(t,1-t)$.

\subsection{Superadditivity on partial direct sums}
A \emph{partial direct sum} with shared first leg is a sum $T_1+\dots+T_m$ of tensors
$T_\ell\in U\otimes V_\ell\otimes W_\ell$ formed in $U\otimes(\bigoplus_\ell V_\ell)\otimes(\bigoplus_\ell
W_\ell)$; it is denoted $T_1\oplus_1\dots\oplus_1T_m$ in \cite{ABZ}.

\begin{lemma}[{\cite[Lemma~4.6]{ABZ}}, quoted]\label{lem:ABZ}
Let $\phi\in\Delta_F$, and suppose that $p:=\log\phi(\langle1,1,2\rangle)$ is positive. Let $m\ge1$ be
an integer. For $\ell\in[m]$, let $T_\ell\in U\otimes V_\ell\otimes W_\ell$ be tensors over $F$. Then
\[
 \phi(T_1\oplus_1\cdots\oplus_1T_m)^{1/p}\ \ge\ \phi(T_1)^{1/p}+\cdots+\phi(T_m)^{1/p}.
\]
\end{lemma}
In our notation $\langle1,1,2\rangle=B_1(2)$ and $p=p_1$: the exponent is the price of the pairing on
the two legs \emph{in which the summands are independent}.

\begin{lemma}[Weighted partial sums]\label{lem:P}
Let $\phi\in\Delta_F$, let $Y=\sum_{v\in\mathcal V}Y_v$ be a finite sum of nonzero tensors in
$V_1\otimes V_2\otimes V_3$, and let $q$ be a probability vector on $\mathcal V$.
\begin{enumerate}
\item[(a)] Let $\{i,j,k\}=\{1,2,3\}$. Suppose there are subspaces $V_j^{(v)}\subseteq V_j$ and
$V_k^{(v)}\subseteq V_k$, each family independent (its sum is direct), with
$Y_v\in V_i\otimes V_j^{(v)}\otimes V_k^{(v)}$ (legs in their natural order). Then
$P(Y)\ge\sum_vq_vP(Y_v)+p_i\,H(q)$.
\item[(b)] If the $Y_v$ lie in independent subspaces at all three legs, then
$P(Y)\ge\sum_vq_vP(Y_v)+H(q)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\pi$ be a permutation of the legs carrying leg $i$ to the first position. By (S1),
$\phi'\colon T\mapsto\phi(\pi^{-1}\cdot T)$ is a spectral point; it satisfies $\phi'(\pi\cdot T)=\phi(T)$,
and $\log\phi'(\langle1,1,2\rangle)=\log\phi(B_i(2))=p_i$ because $\pi^{-1}$ carries the first leg,
which holds the fixed vector of $\langle1,1,2\rangle$, to leg $i$ and the pairing to legs $j,k$. The tensor $\pi\cdot Y$ is the partial
direct sum, with shared first leg $U=V_i$, of the tensors $\pi\cdot Y_v\in
U\otimes V_j^{(v)}\otimes V_k^{(v)}$ (replace $V_j,V_k$ by the direct sums of the given subspaces; this
changes neither $Y$ nor the $Y_v$). If $p_i>0$, Lemma~\ref{lem:ABZ} gives
$\phi(Y)^{1/p_i}\ge\sum_v\phi(Y_v)^{1/p_i}$. Writing the right side as
$\sum_{v:q_v>0}q_v\cdot\phi(Y_v)^{1/p_i}/q_v$ plus nonnegative terms and using concavity of the
logarithm,
\[
 \tfrac1{p_i}P(Y)\ \ge\ \sum_{v}q_v\bigl(\tfrac1{p_i}P(Y_v)-\log q_v\bigr)
 =\tfrac1{p_i}\sum_vq_vP(Y_v)+H(q).
\]
If $p_i=0$, the projection of $V_j$ onto $V_j^{(v)}$ along the other summands (and along a complement
of their sum) sends $Y$ to $Y_v$, so $P(Y)\ge P(Y_v)$ for every $v$, hence
$P(Y)\ge\sum_vq_vP(Y_v)$, which is the claim.

(b) Now $Y\cong\bigoplus_vY_v$, so $\phi(Y)=\sum_v\phi(Y_v)$ and the same use of concavity gives the
claim.
\end{proof}

\subsection{Two lemmas on multinomial counts}
For a probability vector $c$ on a finite set $\Lambda$ let $X_k\sim\Mult(k,c)$ denote the vector of
letter counts of $k$ independent letters of law $c$. For a partition $\rho$ of $\Lambda$ write
$\rho(x)$ for the vector of block sums of $x\in\mathbb R^\Lambda$, and $H_\rho(c)=H(\rho(c))$. For a
continuous function $f$ on the simplex of probability vectors define
\[
 D_nf(c)=n f(c)-\sum_{k=1}^n\E\,f(X_k/k).
\]
\begin{lemma}\label{lem:D}
For every partition $\rho$ of $\Lambda$, every $c$ and every $n\ge1$,
$D_nH_\rho(c)=H(\rho(X_n))$, the entropy of the random vector $\rho(X_n)$.
\end{lemma}
\begin{proof}
It suffices to treat the discrete partition, because $\rho(X_k)\sim\Mult(k,\rho(c))$. Let
$w=(w_1,\dots,w_n)$ be i.i.d.\ letters of law $c$ and let $X^{(k)}$ be the count vector of
$(w_{n-k+1},\dots,w_n)$, so $X^{(k)}\sim\Mult(k,c)$ and $X^{(n)}=X_n$. Since $X^{(n)}$ is a function
of $w$, $nH(c)=H(w)=H(X^{(n)})+H(w\mid X^{(n)})$. By the chain rule
$H(w\mid X^{(n)})=\sum_{t=1}^{n}H(w_t\mid X^{(n)},w_1,\dots,w_{t-1})$. Given $X^{(n)}$ and
$w_1,\dots,w_{t-1}$, the count vector $X^{(n-t+1)}$ of the remaining letters is determined, and by
exchangeability the conditional law of $w_t$ given $(X^{(n)},w_1,\dots,w_{t-1})$ is
$X^{(n-t+1)}/(n-t+1)$: all arrangements of the remaining letters with the given counts are equally
likely. Hence $H(w_t\mid X^{(n)},w_{<t})=\E\,H\bigl(X^{(k)}/k\bigr)$ with $k=n-t+1$, and summing over
$t$ gives $nH(c)-H(X_n)=\sum_{k=1}^n\E H(X_k/k)$.
\end{proof}

\begin{lemma}\label{lem:E}
Let $q$ be a probability vector with $m'\ge1$ entries, all positive, and $Z\sim\Mult(n,q)$. Put
$L_n=\tfrac12\log_2n$. Then for all $n\ge 1$,
\[
 (m'-1)L_n-C_1(q)\ \le\ H(Z)\ \le\ (m'-1)L_n+C_2 ,
\]
where $C_2=\tfrac{m'-1}2\log_2\frac{2\pi e}{3}$ and
\[
 C_1(q)=\sum_{j<m'}\Bigl(\tfrac12\log_2\tfrac{2}{q_{m'}}+\delta_j+\tfrac{2}{e\ln2\,\cdot\,q_{m'}}\Bigr),\quad
 \delta_j=\log_2\frac{0.63}{\sqrt{\beta_j(1-\beta_j)}}>0,\quad \beta_j=\frac{q_j}{q_j+\dots+q_{m'}} .
\]
\end{lemma}
\begin{proof}
\emph{Upper bound.} $Z$ is determined by $Z_1,\dots,Z_{m'-1}$, so $H(Z)\le\sum_{j<m'}H(Z_j)$. If $Y$
is an integer-valued random variable with finite variance and $U$ is uniform on $[0,1)$ and
independent of $Y$, then $Y+U$ has density $t\mapsto\Pr[Y=\lfloor t\rfloor]$, differential entropy
$H(Y)$ and variance $\operatorname{Var}Y+\tfrac1{12}$; since the Gaussian maximises differential
entropy at given variance \cite[Theorem~8.6.5]{CT},
$H(Y)\le\tfrac12\log_2\bigl(2\pi e(\operatorname{Var}Y+\tfrac1{12})\bigr)$. Here
$\operatorname{Var}Z_j=nq_j(1-q_j)\le n/4$ and $n/4+1/12\le n/3$.

\emph{Lower bound.} First, for $S\sim\mathrm{Bin}(N,\beta)$ with $N\ge1$ and $0<\beta<1$,
\begin{equation}\label{eq:binmax}
 \max_k\Pr[S=k]\le\frac{\sqrt{\pi}}{2\sqrt2}\cdot\frac{1}{\sqrt{N\beta(1-\beta)}}
 <\frac{0.63}{\sqrt{N\beta(1-\beta)}} .
\end{equation}
Indeed, with $\psi$ the characteristic function of $S$,
$\Pr[S=k]=\frac1{2\pi}\int_{-\pi}^{\pi}\psi(t)e^{-ikt}\,dt\le\frac1{2\pi}\int_{-\pi}^{\pi}|\psi(t)|\,dt$,
$|\psi(t)|^2=\bigl(1-2\beta(1-\beta)(1-\cos t)\bigr)^N\le\exp\bigl(-2N\beta(1-\beta)(1-\cos t)\bigr)$,
and $1-\cos t\ge 2t^2/\pi^2$ on $[-\pi,\pi]$, so
$\int|\psi|\le\int_{\mathbb R}\exp(-2N\beta(1-\beta)t^2/\pi^2)\,dt=\pi^{3/2}/\sqrt{2N\beta(1-\beta)}$.
Since $H(S)\ge-\log_2\max_k\Pr[S=k]$ and $H(S)\ge0$, for every $N\ge0$
\begin{equation}\label{eq:binent}
 H(S)\ \ge\ \bigl(\tfrac12\log_2N-\log_2\tfrac{0.63}{\sqrt{\beta(1-\beta)}}\bigr)_+\quad(N\ge1),\qquad H(S)\ge0\quad(N=0).
\end{equation}
By the chain rule $H(Z)=\sum_{j<m'}H(Z_j\mid Z_1,\dots,Z_{j-1})$, and given $Z_1,\dots,Z_{j-1}$ the
variable $Z_j$ is binomial with parameters $N_j=n-Z_1-\dots-Z_{j-1}$ and $\beta_j$. Let
$\mathcal E_j=\{N_j\ge nq_{m'}/2\}$. Since $N_j\ge Z_{m'}$ and $Z_{m'}\sim\mathrm{Bin}(n,q_{m'})$,
Chebyshev's inequality gives $\Pr[\mathcal E_j^{\,c}]\le\Pr[Z_{m'}<nq_{m'}/2]\le 4/(nq_{m'})=:\eta$.
On $\mathcal E_j$ (where $N_j\ge1$ unless $n=0$) the bound \eqref{eq:binent} is at least
$(L_n-a_j)_+$ with $a_j=\tfrac12\log_2\tfrac{2}{q_{m'}}+\delta_j\ge0$. Hence
\[
 H(Z_j\mid Z_{<j})\ \ge\ (1-\eta)_+\,(L_n-a_j)_+\ \ge\ L_n-a_j-\eta L_n ,
\]
where the last inequality is checked in the four cases given by the signs of $1-\eta$ and $L_n-a_j$,
using $0\le L_n-a_j\le L_n$ in the case where both are nonnegative. Finally
$\eta L_n=\frac{2\log_2n}{nq_{m'}}\le\frac{2}{e\ln2\cdot q_{m'}}$ because $\ln n/n\le1/e$. Summing over
$j<m'$ gives the lower bound.
\end{proof}
The only consequence used below is: \emph{for fixed $q$ with all entries positive,
$H(Z)=(m'-1)L_n+O(1)$ as $n\to\infty$}, with an $O(1)$ depending on $q$. The explicit constants are
not needed.

\section{The inequality}\label{sec:ineq}
\begin{definition}\label{def:structure}
A \emph{letter structure} $\fS=(\Lambda;\pi_1,\pi_2,\pi_3)$ is a finite set $\Lambda$ with three
partitions; $\pi_i(\ell)$ is the block of $\pi_i$ containing $\ell$, and $m=|\Lambda|$, $m_i=|\pi_i|$.
An \emph{$\fS$-tensor} over $F$ consists of spaces $V_i=\bigoplus_{B\in\pi_i}V_{i,B}$ $(i=1,2,3)$ and
tensors $\cT_\ell\in V_{1,\pi_1(\ell)}\otimes V_{2,\pi_2(\ell)}\otimes V_{3,\pi_3(\ell)}$, $\ell\in\Lambda$
(possibly zero); we write $\cT=\sum_\ell\cT_\ell$ and call the $\cT_\ell$ its blocks. For
$I\subseteq\Lambda$ the \emph{face} $\fS|_I$ is $I$ with the restricted partitions, and
$\cT_I=\sum_{\ell\in I}\cT_\ell$ is an $\fS|_I$-tensor. A set $S\subseteq\Lambda$ is \emph{visible at
$i$} if it is a union of blocks of $\pi_i$.
\end{definition}
We consider two hypotheses on $\fS$.
\begin{enumerate}
\item[(H1)] For every nonempty $I\subseteq\Lambda$ there are integers $w_i(B)$ ($i=1,2,3$,
$B\in\pi_i$) with $\sum_iw_i(\pi_i(\ell))=0$ for $\ell\in I$ and $\ge1$ for $\ell\notin I$.
\item[(H2)] For every $I\subseteq\Lambda$ with $|I|\ge2$ there are sets $S_1,\dots,S_{|I|-1}\subseteq I$
such that, for the face $\fS|_I$: (a) each $S_t$ is visible at two or at three legs; (b) for each $t$
the partition $\rho_t$ of $I$ generated by $S_1,\dots,S_t$ has exactly $t+1$ blocks; (c) for each leg
$i$, exactly $m_i(I)-1$ of the sets are visible at $i$, where $m_i(I)$ is the number of blocks of
$\pi_i|_I$.
\end{enumerate}
Both hypotheses pass to faces: for (H2) this is built in, and weights for $I\subseteq J$ in $\fS$
restrict to weights in $\fS|_J$.

\begin{lemma}\label{lem:basic}
Assume (H1) and (H2). Let $\cT$ be an $\fS$-tensor.
\begin{enumerate}
\item[(i)] For every nonempty $I$, $\cT\unrhd\cT_I$; hence $\phi(\cT)\ge\phi(\cT_I)$ for every
$\phi\in\Delta_F$.
\item[(ii)] Two distinct letters lie in different sectors at two legs at least.
\item[(iii)] In (H2), $(1,\mathbf 1_{S_1},\dots,\mathbf 1_{S_t})$ is a basis of the space of
$\rho_t$-measurable functions on $I$. Hence for a count vector $x\in\mathbb N^I$ the numbers
$\nu_s(x)=\sum_{\ell\in S_s}x_\ell$ $(s\le t)$ together with $|x|$ determine $\rho_t(x)$ and conversely,
by an invertible affine map; and $\rho_{|I|-1}$ is the discrete partition.
\item[(iv)] In (H2), the number $r_i$ of sets $S_t$ not visible at leg $i$ equals $|I|-m_i(I)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $g_t$ act on $V_{i,B}$ by the scalar $t^{w_i(B)}$, with the weights of (H1) for $I$. Then
$g_t\cT=\cT_I+\sum_{\ell\notin I}t^{\,w(\ell)}\cT_\ell$ with all $w(\ell)\ge1$, a degeneration; apply
(S1). (ii) Apply (H2) to $I=\{\ell,\ell'\}$: the only candidates for $S_1$ are $\{\ell\}$ and
$\{\ell'\}$, and visibility at leg $i$ means that $\ell,\ell'$ are in different blocks of $\pi_i$.
(iii) Each $S_s$ is a union of blocks of $\rho_t$ for $s\le t$, so the $t+1$ functions lie in the
$(t+1)$-dimensional space of $\rho_t$-measurable functions. By (b), $S_t$ is not a union of blocks of
$\rho_{t-1}$, so $\mathbf 1_{S_t}$ is not $\rho_{t-1}$-measurable; by induction the functions are
linearly independent. The count of a block of $\rho_t$ is the pairing of its indicator with $x$.
(iv) Each set is visible at two or three legs, so it is counted in $r_i$ for at most one $i$, and by
(c) $r_i=(|I|-1)-(m_i(I)-1)$.
\end{proof}

\begin{theorem}\label{thm:main}
Let $\fS$ be a letter structure satisfying (H1) and (H2). Let $F$ be a field, $\phi\in\Delta_F$,
$\cT$ an $\fS$-tensor over $F$ and $c$ a probability vector on $\Lambda$ with $c_\ell=0$ whenever
$\cT_\ell=0$. Then, with the convention that terms with $c_\ell=0$ are omitted from the sum (so that
$P(\cT_\ell)$ is only used for $\cT_\ell\neq0$),
\[
 P(\cT)\ \ge\ \sum_{\ell}c_\ell P(\cT_\ell)+G(c),\qquad
 G(c)=\theta_1H_{\pi_1}(c)+\theta_2H_{\pi_2}(c)+\theta_3H_{\pi_3}(c)+\theta_0H(c).
\]
\end{theorem}
\begin{proof}
We argue by induction on $m=|\Lambda|$. For $m=1$ the claim is $P(\cT)\ge P(\cT)$. Let $m\ge2$ and
assume the theorem for all faces $\fS|_I$, $I\ne\Lambda$, with their potentials $G_I$; note that
$G_I(c)=G(c)$ when $c$ is supported in $I$, because the lumped entropies agree. Fix $\phi$, fix
$\epsilon>0$ and put
\[
 G_\epsilon=G-\epsilon H,\qquad \Phi(\cT,c)=P(\cT)-\sum_\ell c_\ell P(\cT_\ell)-G_\epsilon(c),\qquad
 b=\inf\Phi(\cT,c),
\]
the infimum over all $\fS$-tensors $\cT\neq 0$ over $F$ (all dimensions, all blocks) and all $c$
supported on the nonzero blocks of $\cT$. By Lemma~\ref{lem:basic}(i) with $I=\{\ell\}$,
$P(\cT)\ge P(\cT_\ell)$ for each nonzero block, so $\Phi\ge-\max G_\epsilon>-\infty$ and $b$ is finite.
We show $b\ge0$; letting $\epsilon\to0$ then proves the theorem. Suppose $b<0$.

\par \emph{Step 1: laws without full support.} Let $c$ be supported on the nonzero
blocks of $\cT$ and put $I=\supp c$. If $I\ne\Lambda$ then by Lemma~\ref{lem:basic}(i) and the
induction hypothesis $P(\cT)\ge P(\cT_I)\ge\sum_\ell c_\ell P(\cT_\ell)+G(c)$, so
$\Phi(\cT,c)\ge\epsilon H(c)\ge0$.

\par \emph{Step 2: a minimising sequence has an interior limit.} Choose
$(\cT^{(j)},c^{(j)})$ with $\Phi\to b$; by Step~1 and $b<0$ we may assume every $c^{(j)}$ has full
support, so all blocks of $\cT^{(j)}$ are nonzero. Passing to a subsequence, $c^{(j)}\to c^*$. Suppose
$I=\supp c^*\ne\Lambda$. Write $c=c^{(j)}$, $\cT=\cT^{(j)}$, $c(I)=\sum_{\ell\in I}c_\ell$, and let
$c|I$ be the conditional law on $I$. The induction hypothesis for $\cT_I$ and
Lemma~\ref{lem:basic}(i) give
\[
 P(\cT)\ge\sum_{\ell\in I}\frac{c_\ell}{c(I)}P(\cT_\ell)+G_I(c|I),\qquad
 P(\cT)\ge P(\cT_\ell)\quad(\ell\notin I).
\]
Multiply the first inequality by $c(I)$, the others by $c_\ell$, and add:
$P(\cT)\ge\sum_\ell c_\ell P(\cT_\ell)+c(I)G_I(c|I)$. Therefore
\begin{align*}
 \Phi(\cT^{(j)},c^{(j)})\ &\ge\ c^{(j)}(I)\,G_I\bigl(c^{(j)}|I\bigr)-G\bigl(c^{(j)}\bigr)+\epsilon H\bigl(c^{(j)}\bigr)\\
 &\xrightarrow[j\to\infty]{}\ G_I(c^*)-G(c^*)+\epsilon H(c^*)=\epsilon H(c^*)\ \ge0,
\end{align*}
by continuity of $G$, $G_I$ and $H$ on the closed simplices and $c^{(j)}(I)\to1$,
$c^{(j)}|I\to c^*$. This contradicts $\Phi(\cT^{(j)},c^{(j)})\to b<0$. Hence $c^*$ has full support.

\par \emph{Step 3: type classes are $\fS$-tensors.} Let $\cT$ be an $\fS$-tensor with all
blocks nonzero. For $x\in\mathbb N^\Lambda$ with $|x|=k$ let
\[
 T_x=\sum_{(\ell_1,\dots,\ell_k)\text{ with letter counts }x}\cT_{\ell_1}\otimes\dots\otimes\cT_{\ell_k}
 \ \in\ V_1^{\otimes k}\otimes V_2^{\otimes k}\otimes V_3^{\otimes k},\qquad T_0=\langle1\rangle,
\]
so that $\cT^{\otimes n}=\sum_{|x|=n}T_x$. For a vector $\kappa\in\mathbb N^{\pi_i}$ with $|\kappa|=k$
let $K_i(\kappa)\subseteq V_i^{\otimes k}$ be the sum of the spaces
$V_{i,B_1}\otimes\dots\otimes V_{i,B_k}$ over the words $(B_1,\dots,B_k)$ of blocks of $\pi_i$ with
counts $\kappa$. The spaces $V_{i,B_1}\otimes\dots\otimes V_{i,B_k}$, over all words, form a direct sum
decomposition of $V_i^{\otimes k}$; hence the $K_i(\kappa)$, over all $\kappa$, are independent. The
term $\cT_{\ell_1}\otimes\dots\otimes\cT_{\ell_k}$ lies at leg $i$ in the space of the word
$(\pi_i(\ell_1),\dots,\pi_i(\ell_k))$; so $T_x$ lies at leg $i$ in $K_i(\pi_i(x))$. By
Lemma~\ref{lem:basic}(ii) distinct words of letters have distinct triples of sector words, so the
terms of $T_x$ lie in independent subspaces of the triple tensor product and $T_x\ne0$.

Now split off the first tensor factor. For $|x|=k\ge1$,
$T_x=\sum_{\ell:x_\ell\ge1}\cT_\ell\otimes T_{x-e_\ell}$. At leg $i$ decompose
\[
 K_i(\pi_i(x))=\bigoplus_{B\in\pi_i}V_{i,B}\otimes K_i\bigl(\pi_i(x)-e_B\bigr)
\]
(summands with a negative entry are zero). Since $\pi_i(x-e_\ell)=\pi_i(x)-e_{\pi_i(\ell)}$, the tensor
$\cT_\ell\otimes T_{x-e_\ell}$ lies at leg $i$ in the summand indexed by $B=\pi_i(\ell)$. Thus
\emph{$T_x$, with these sectors and with blocks $\cT_\ell\otimes T_{x-e_\ell}$ (zero when $x_\ell=0$),
is an $\fS$-tensor}, and the law $x/k$ is supported on its nonzero blocks. By the definition of $b$,
$\Phi(T_x,x/k)\ge b$, that is, by multiplicativity of $\phi$,
\[
 P(T_x)\ \ge\ \sum_{\ell}\frac{x_\ell}{k}\bigl(P(\cT_\ell)+P(T_{x-e_\ell})\bigr)+G_\epsilon(x/k)+b .
\]
With $V(x)=P(T_x)-\sum_\ell x_\ell P(\cT_\ell)$ this reads
\begin{equation}\label{eq:rec}
 V(x)\ \ge\ G_\epsilon(x/k)+b+\sum_\ell\frac{x_\ell}{k}\,V(x-e_\ell),\qquad V(0)=0 .
\end{equation}
Let $c$ be any probability vector with full support, $w$ a word of $n$ i.i.d.\ letters of law $c$ and
$X^{(k)}$ the count vector of its last $k$ letters, as in the proof of Lemma~\ref{lem:D}. Given
$X^{(k)}=x$, the vector $X^{(k-1)}$ equals $x-e_\ell$ with probability $x_\ell/k$. Taking expectations
in \eqref{eq:rec} gives $\E V(X^{(k)})\ge\E G_\epsilon(X^{(k)}/k)+b+\E V(X^{(k-1)})$, and by induction
\begin{equation}\label{eq:tel}
 \E\,V(X_n)\ \ge\ nb+\sum_{k=1}^n\E\,G_\epsilon(X_k/k)=nb+nG_\epsilon(c)-D_nG_\epsilon(c).
\end{equation}

\par \emph{Step 4: separating the count vector.} Let $S_1,\dots,S_{m-1}$ be the sets of
(H2) for $I=\Lambda$, $\rho_t$ the partitions they generate, $\nu_t(x)=\sum_{\ell\in S_t}x_\ell$, and
let $d_t=1$ if $S_t$ is visible at all three legs and $d_t=p_i$ if $i$ is the unique leg at which
$S_t$ is not visible. For a sequence $v=(v_1,\dots,v_t)$, $0\le t\le m-1$, put
$Y_v=\sum\{T_x:|x|=n,\ \nu_s(x)=v_s\ (s\le t)\}$; thus $Y_\emptyset=\cT^{\otimes n}$, and for $t=m-1$
each $Y_v$ is a single $T_x$ or zero, by Lemma~\ref{lem:basic}(iii). A nonempty sum of tensors $T_x$
with distinct $x$ is nonzero: by Lemma~\ref{lem:basic}(iii) and (H2)(a) the triple
$(\pi_1(x),\pi_2(x),\pi_3(x))$ determines $x$, so the $T_x$ lie in the independent subspaces
$K_1(\pi_1(x))\otimes K_2(\pi_2(x))\otimes K_3(\pi_3(x))$, and each $T_x\neq0$. Fix $v$ of length $t-1$ with
$Y_v\ne0$; then $Y_v=\sum_{u}Y_{(v,u)}$. If $S_t$ is visible at leg $j$, then $\nu_t(x)$ is a function
of $\pi_j(x)$, so $Y_{(v,u)}$ lies at leg $j$ in $\bigoplus\{K_j(\kappa):\nu_t(\kappa)=u\}$, and these
spaces are independent for different $u$. Hence the nonzero tensors among the $Y_{(v,u)}$ satisfy the
hypothesis of Lemma~\ref{lem:P}(b) if $S_t$ is visible at all legs, and of Lemma~\ref{lem:P}(a) with
shared leg $i$ if $S_t$ is visible exactly at the two legs $j,k\ne i$; in both cases, for every
probability vector $q$ on the values $u$ with $Y_{(v,u)}\neq0$,
\[
 P(Y_v)\ \ge\ \sum_uq_uP(Y_{(v,u)})+d_t\,H(q).
\]
Apply this with $q$ the conditional law of $\nu_t(X_n)$ given $\nu_s(X_n)=v_s$ $(s<t)$, where
$X_n\sim\Mult(n,c)$ (all $T_x$ are nonzero, so every value of positive probability is admissible),
for $t=1,\dots,m-1$ in turn. The result is
\begin{equation}\label{eq:hash}
\begin{aligned}
 nP(\cT)=P(\cT^{\otimes n})\ &\ge\ \E\,P(T_{X_n})+\mathrm{gain}_n(c),\\
 \mathrm{gain}_n(c)&=\sum_{t=1}^{m-1}d_t\,H\bigl(\nu_t(X_n)\mid\nu_1(X_n),\dots,\nu_{t-1}(X_n)\bigr).
\end{aligned}
\end{equation}
By Lemma~\ref{lem:basic}(iii), $H(\nu_1(X_n),\dots,\nu_t(X_n))=H(\rho_t(X_n))$, so
$\mathrm{gain}_n(c)=\sum_td_t\,[H(\rho_t(X_n))-H(\rho_{t-1}(X_n))]$ with $\rho_0$ the trivial partition.

\par \emph{Step 5: comparison.} Since
$\E P(T_{X_n})=\E V(X_n)+n\sum_\ell c_\ell P(\cT_\ell)$, combining \eqref{eq:hash} and \eqref{eq:tel}
gives, for every $\fS$-tensor $\cT$ with all blocks nonzero, every $c$ of full support and every
$n\ge1$,
\begin{equation}\label{eq:key}
 n\bigl(\Phi(\cT,c)-b\bigr)\ \ge\ \mathrm{gain}_n(c)-D_nG_\epsilon(c)=:\Gamma_n(c).
\end{equation}
For fixed $n$, $\Gamma_n$ is a continuous function of $c$ on the closed simplex: the probabilities of
$\Mult(k,c)$ are polynomials in $c$, the entropies $H(\rho_t(X_n))$ are finite sums of terms
$-\Pr\log_2\Pr$, which are continuous, and $D_nG_\epsilon(c)=nG_\epsilon(c)-\sum_{k\le n}\sum_{x}\Pr[X_k=x]
G_\epsilon(x/k)$ is a finite sum of continuous functions. Apply \eqref{eq:key} to the minimising
sequence of Step~2 and let $j\to\infty$ with $n$ fixed: the left side tends to $0$ and the right side
to $\Gamma_n(c^*)$. Hence
\begin{equation}\label{eq:contr}
 \Gamma_n(c^*)\le0\qquad\text{for every }n\ge1 .
\end{equation}
Now let $n\to\infty$ at the fixed law $c^*$, which has full support. By Lemma~\ref{lem:E},
$H(\rho(X_n))=(|\rho|-1)L_n+O(1)$ for every partition $\rho$. Hence
$\mathrm{gain}_n(c^*)=\bigl(\sum_td_t\bigr)L_n+O(1)$, and by Lemma~\ref{lem:basic}(iv)
\[
 \sum_td_t=(m-1)-\sum_{i=1}^3(1-p_i)\,r_i=(m-1)-\sum_{i=1}^3\theta_i(m-m_i).
\]
By Lemma~\ref{lem:D},
$D_nG_\epsilon(c^*)=\sum_i\theta_iH(\pi_i(X_n))+(\theta_0-\epsilon)H(X_n)
=\bigl[\sum_i\theta_i(m_i-1)+(\theta_0-\epsilon)(m-1)\bigr]L_n+O(1)$, and since
$\theta_0=1-\theta_1-\theta_2-\theta_3$ the bracket equals $(m-1)-\sum_i\theta_i(m-m_i)-\epsilon(m-1)$.
Therefore
\[
 \Gamma_n(c^*)=\epsilon\,(m-1)\,L_n+O(1)\ \longrightarrow\ +\infty ,
\]
contradicting \eqref{eq:contr}. Hence $b\ge0$.
\end{proof}

\begin{remark}\label{rem:scope}
(1) Nothing is assumed about $\omega$, the field, or the sign of $\theta_0$.
(2) For two letters in the same sector at leg $i$ and different sectors elsewhere, the theorem is
Lemma~\ref{lem:P}(a). (3) Hypothesis (H2) cannot be dropped, at least if $\omega\ge9/4$. For
$W=e_{100}+e_{010}+e_{001}$ with its three terms as letters, (H1) holds but no nonempty proper subset
is visible at two legs, and the conclusion would give
$\log_2\Rt(W)\ge(1-\tfrac\omega3)\sum_ih(c_i)+(\omega-2)H(c)$, which at $\omega=9/4$ and the uniform
law is $1.085>1$; this is false since $\Rt(W)=2$. We do not know whether (H1) is needed. (4) Step~4 is where the structure enters: each count $\nu_t$ is seen by
two legs, and its entropy is paid at the price of the pairing between them.
\end{remark}

\section{The chain and the star}\label{sec:cs}
\begin{proposition}\label{prop:H}
The chain and the star of Theorem~\ref{thm:main-intro} satisfy (H1) and (H2). Consequently
Theorem~\ref{thm:main-intro} holds.
\end{proposition}
\begin{proof}
By the symmetries (reversal $0\leftrightarrow3$, $1\leftrightarrow2$ with legs $1\leftrightarrow2$
for the chain; simultaneous permutations of $\sa,\sbb,\scc$ and of the legs for the star) it suffices to
treat the subsets in Table~\ref{tab:H}. The table lists $m_i(I)$ and sets $S_t$ with the legs at which
they are visible; (a), (b), (c) of (H2) are read off. For (H1): in the chain every letter has a
sector containing no other letter at some leg ($0$: legs $2,3$; $1$: leg $2$; $2$: leg $1$; $3$: legs
$1,3$), and in the star so do $\sa,\sbb,\scc$; giving weight $1$ to one such sector of each letter
outside $I$ and $0$ elsewhere works unless $\fS$ is the star and $\se\notin I$. In that case give
weight $1$ to the sector $\{\sa,\se\}$ at leg $1$ and weight $-1$ to the sector $\{\sa\}$ at leg $2$,
keeping weight $1$ on a private sector of each of $\sbb,\scc$ not in $I$: then $\sa$ has weight $0$,
$\se$ has weight $1$, and $\sbb,\scc$ have weight $0$ or $1$ as required; if $\sa\notin I$ use the
same construction with $\sbb$ or $\scc$ in the role of $\sa$ (at least one of $\sa,\sbb,\scc$ lies in
$I$). The script \texttt{verify\_structures.py}
checks (H1) and (H2) for all $15+15$ nonempty subsets by exhaustive search.
\end{proof}
\begin{table}[h]\centering\small
\begin{tabular}{lll}\toprule
$I$ (chain) & $(m_1,m_2,m_3)$ & sets and legs seeing them\\\midrule
$\{0,1,2,3\}$ & $(3,3,3)$ & $\{0\}$: 2,3; $\{3\}$: 1,3; $\{0,1\}$: 1,2\\
$\{0,1,2\}$ & $(2,3,2)$ & $\{0\}$: 2,3; $\{2\}$: 1,2\\
$\{0,1,3\}$ & $(2,3,3)$ & $\{0\}$: 2,3; $\{3\}$: 1,2,3\\
$\{0,1\}$ & $(1,2,2)$ & $\{0\}$: 2,3\\
$\{1,2\}$ & $(2,2,1)$ & $\{1\}$: 1,2\\
$\{0,2\},\{0,3\},\{1,3\}$ & $(2,2,2)$ & one letter: 1,2,3\\\midrule
$I$ (star) & & \\\midrule
$\{\sa,\sbb,\scc,\se\}$ & $(3,3,3)$ & $\{\sa\}$: 2,3; $\{\sbb\}$: 1,3; $\{\scc\}$: 1,2\\
$\{\sa,\sbb,\scc\}$ & $(3,3,3)$ & $\{\sa\}$: 1,2,3; $\{\sbb\}$: 1,2,3\\
$\{\sa,\sbb,\se\}$ & $(2,2,3)$ & $\{\sa\}$: 2,3; $\{\sbb\}$: 1,3\\
$\{\sa,\se\}$ & $(1,2,2)$ & $\{\sa\}$: 2,3\\
$\{\sa,\sbb\}$ & $(2,2,2)$ & $\{\sa\}$: 1,2,3\\\bottomrule
\end{tabular}
\caption{Visible sets for hypothesis (H2), up to symmetry.}\label{tab:H}
\end{table}

\begin{corollary}\label{cor:rank}
Let $T$ be a chain or a star tensor all of whose four blocks are nonzero of rank one, over a field
$F$, and $\omega=\omega_F$. Then for every probability vector $c$ on the letters
\begin{equation}\label{eq:rankbound}
 \log_2\Rt(T)\ \ge\ \bigl(1-\tfrac{\omega}{3}\bigr)\bigl(H_{\pi_1}(c)+H_{\pi_2}(c)+H_{\pi_3}(c)\bigr)+(\omega-2)H(c),
\end{equation}
and the right side is nondecreasing in $\omega$. For every $\phi\in\Delta_F$,
$\log_2\phi(T)\ge\max_c\bigl[\sum_i\theta_iH_{\pi_i}(c)+\theta_0H(c)\bigr]$.
\end{corollary}
\begin{proof}
The last assertion is Theorem~\ref{thm:main-intro} with $P(\cT_\ell)=0$. By (S3) there is $\phi$ with
$s(\phi)=\omega$. Let $\sigma$ be the cyclic permutation of the legs; by (S1) the maps
$\phi_j=\phi\circ\sigma^{j}$, $j=0,1,2$, are spectral points, and their price vectors
$(p_1,p_2,p_3)$ are the three cyclic rotations of that of $\phi$. The bound of
Theorem~\ref{thm:main-intro} is affine in $(p_1,p_2,p_3)$, so by (S2)
\[
 \log_2\Rt(T)\ge\tfrac13\sum_{j}\log_2\phi_j(T)\ge
 \bigl(1-\tfrac{\omega}3\bigr)\sum_iH_{\pi_i}(c)+(\omega-2)H(c).
\]
The derivative of the right side in $\omega$ is $H(c)-\tfrac13\sum_iH_{\pi_i}(c)\ge0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:U2}]
Number the four terms of \eqref{eq:U2} $0,1,2,3$ in the order written. The terms $0,1$ share $x_1$ on
leg one, the terms $1,2$ share $z_2$ on leg three, the terms $2,3$ share $y_3$ on leg two, and there
are no other coincidences of basis vectors; so $U_2$ is a chain tensor whose sectors are the lines
spanned by the nine basis vectors, with rank-one blocks. (That \eqref{eq:U2} is the multiplication tensor:
$e_{11}e_{11}=e_{11}$, $e_{11}e_{12}=e_{12}$, $e_{12}e_{22}=e_{12}$, $e_{22}e_{22}=e_{22}$ are the
nonzero products of basis elements.)

\emph{Lower bound.} Take $c=(\tfrac t2,\tfrac{1-t}2,\tfrac{1-t}2,\tfrac t2)$. Then
$H_{\pi_1}=H_{\pi_2}=H(\tfrac12,\tfrac{1-t}2,\tfrac t2)=1+\tfrac12h(t)$,
$H_{\pi_3}=H(\tfrac t2,1-t,\tfrac t2)=h(t)+t$ and $H(c)=1+h(t)$, so the right side of
\eqref{eq:rankbound} is
\[
 \tfrac\omega3+\tfrac\omega3\,h(t)+\bigl(1-\tfrac\omega3\bigr)t .
\]
Since $\max_t[h(t)+\gamma t]=\log_2(1+2^{\gamma})$, attained at $t=2^\gamma/(1+2^\gamma)$, the choice
$\gamma=3/\omega-1$ gives $\tfrac\omega3\log_2(2+2^{3/\omega})$. The function
$\omega\mapsto(2+2^{3/\omega})^{\omega/3}$ is strictly increasing (it is a maximum over $t$ of functions with derivative
$\tfrac13(1+h(t)-t)$ in $\omega$, positive for $t<1$, and the maximiser is less than $1$), equals $3.0998\ldots$
at $9/4$, and crosses $3$ between $2.15$ and $2.16$ (certified in ball arithmetic,
\texttt{certify.py}).

\emph{Upper bound.} We use the two decompositions of \cite{INC}:
$U_2=x_1(y_1z_1+y_2z_2)+y_3(x_2z_2+x_3z_3)$ is a sum of a copy of $B_1(2)$ and a copy of $B_2(2)$,
and $U_2=x_1y_1z_1+(x_1y_2+x_2y_3)z_2+x_3y_3z_3$ is a sum of two rank-one tensors and a copy of
$B_3(2)$. By (S4), $\phi(U_2)\le\min\{2^{p_1}+2^{p_2},\,2+2^{p_3}\}$ for every $\phi$. Let
$\tau=p_1+p_2$. Since $p_1,p_2\le1$ and $t\mapsto2^t$ is convex, $2^{p_1}+2^{p_2}\le 2+2^{\tau-1}$
if $\tau\ge1$, and $\le 3$ otherwise; and $p_3\le\omega-\tau$. If $\tau\le(\omega+1)/2$ the
first bound is at most $2+2^{(\omega-1)/2}$ (note $2+2^{(\omega-1)/2}\ge3$); otherwise the second is.
Now use $\Rt=\max_\phi\phi$ \cite{Str88}.

\emph{Pointwise bound.} For the uniform law $H_{\pi_i}=\tfrac32$ and $H=2$, so
$P(U_2)\ge\tfrac32(3-s)+2(s-2)=\tfrac12(s+1)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:star}]
With letters $\sa=e_{000}$, $\sbb=e_{111}$, $\scc=e_{222}$, $\se=e_{012}$, the term $\se$ shares its
first index with $\sa$, its second with $\sbb$ and its third with $\scc$, and there are no other
coincidences; so $M$ is
a star tensor with rank-one blocks. Take the law $(u,u,u,1-3u)$ with $u=28855/100000$:
$H_{\pi_i}=H(1-2u,u,u)$ for all $i$. For $\omega=9/4$ the right side of \eqref{eq:rankbound} is
$\tfrac14(3H_{\pi_1}+H)=1.65522\ldots$ and $2^{1.65522}>3.1497$ (ball arithmetic, \texttt{certify.py});
it is nondecreasing in $\omega$. Moreover the bound exceeds $3$ for every $\omega>2$: with the law
$(u,u,u,1-3u)$ the right side of \eqref{eq:rankbound} equals $\log_23$ at $u=\tfrac13$, and its
derivative in $u$ is $(3-\omega)\cdot2\log_2\tfrac{1-2u}{u}+(\omega-2)\cdot3\log_2\tfrac{1-3u}{u}$, which
tends to $-\infty$ as $u\uparrow\tfrac13$; so the value at some $u<\tfrac13$ exceeds $\log_23$. We write
$\mu(\omega)>3$ for the supremum over $u$ of the resulting bound. For the pointwise bound,
$P(M)\ge(3-s)H_{\pi_1}+(s-2)H$ and $P(M)/s=(H-H_{\pi_1})+(3H_{\pi_1}-2H)/s$ is decreasing in $s$ because
$3H_{\pi_1}>2H$ at this law; at $s=9/4$ it exceeds $0.7356$. For the upper bound group $e_{012}$ with
$e_{000}$ (a copy of $B_1(2)$), with $e_{111}$ ($B_2(2)$) or with $e_{222}$ ($B_3(2)$): by (S4)
$\phi(M)\le2+2^{\min_ip_i}\le2+2^{s/3}$.
\end{proof}

\section{Tensors of format three by three by three}\label{sec:333}
\subsection{The classification used}
We work over $\C$. We use the classification of the orbits of
$\mathrm{SL}_3\times\mathrm{SL}_3\times\mathrm{SL}_3$ on $\C^3\otimes\C^3\otimes\C^3$ due to Nurmiev
\cite{N} in the corrected form of Di~Trani, de~Graaf and Marrani \cite[Theorem~1.1, Tables~1 and
3--5]{DGM}, as organised in \cite[Section~7]{S2}: every concise tensor is, up to the action of
$\mathrm{GL}_3^{\times3}$ and permutations of the legs, a member of one of 31 strata
\cite[Proposition~7.1]{S2}. Write $ijk$ for $e_i\otimes e_j\otimes e_k$ and
\[
 \sU=000+111+222,\qquad \sV=012+120+201,\qquad \sW=021+210+102 .
\]
The strata are: the semisimple families $\mathrm{S1}=a\sU+b\sV+d\sW$ ($abd\ne0$,
$(a^3+b^3+d^3)^3\ne(3abd)^3$), $\mathrm{S2}=a\sU+b\sV$ ($ab(a^3+b^3)\ne0$), $\mathrm{S3}=a\sU$,
$\mathrm{S4}=a(\sV-\sW)$; the nilpotent forms N01--N08, N10, N11, N14; and the mixed families, a
semisimple part of type S2, S3 or S4 plus the words listed in Table~\ref{tab:faces}. The border rank
is $3$ on S3, N08, N10, N14 and at least $4$ on every other stratum
\cite[Proposition~7.1]{S2}; the lower bounds there come from Strassen's equation and
$7\times7$ minors, and the identification of the border-rank-three orbits from \cite{BL}. (In
\cite{S2} some strata are split according to whether two parameters have equal cubes; the split is
irrelevant here.)

\subsection{Faces}
Let $T=\sum_{w}t_w\,w$ in the basis of words, with support $\{w:t_w\ne0\}$, and let
$\lambda=(\lambda_1,\lambda_2,\lambda_3)$ be three integer weight functions on $\{0,1,2\}$. If the minimum of
$\lambda(ijk)=\lambda_1(i)+\lambda_2(j)+\lambda_3(k)$ over the support is attained exactly on a subset
$\mathcal F$, then $T\unrhd T_{\mathcal F}=\sum_{w\in\mathcal F}t_ww$ (act by $t^{\lambda_i}$ on the basis
of leg $i$ and rescale). We call $\mathcal F$ a \emph{face}.

\begin{lemma}\label{lem:norm}
Let $\mathcal F$ be a set of four words forming a chain or a star, that is, the four words can be
labelled so that the coincidences of indices among them are exactly those of the chain or star
structure. Then for all nonzero coefficients, $\sum_{w\in\mathcal F}t_ww$ is isomorphic to a chain or
star tensor with rank-one blocks, hence (after a permutation of the legs) to $U_2$, respectively to
$M$.
\end{lemma}
\begin{proof}
In a chain or star with rank-one blocks the four terms use $3+3+3=9$ basis vectors and the $4\times9$
incidence matrix between terms and basis vectors has rank four: in the chain each term contains a
basis vector occurring in no other term; in the star the three terms other than the centre do, and
the row of the centre is independent of them because the centre does not contain those three
vectors. Hence rescaling the nine basis vectors realises any prescribed nonzero
coefficients. A chain of words is, by definition, the structure of \eqref{eq:U2} after a permutation
of the legs; the bounds of Theorem~\ref{thm:U2} are invariant under permutations of the legs because
$\Rt$ is.
\end{proof}

\begin{lemma}[Six words; \cite{CW}, \cite{Wang}]\label{lem:six}
Let $T=x_0\otimes Q_1+y_0\otimes Q_2+z_0\otimes Q_3$, where the three legs are
$\langle x_0\rangle\oplus X'$, $\langle y_0\rangle\oplus Y'$, $\langle z_0\rangle\oplus Z'$ with
$\dim X'=\dim Y'=\dim Z'=2$ and $Q_1\in Y'\otimes Z'$, $Q_2\in X'\otimes Z'$, $Q_3\in X'\otimes Y'$ are
nondegenerate. Then $\Rt(T)^3\ge\tfrac{27}{4}\,2^{\omega}$; in particular $\Rt(T)>3.178$ if
$\omega\ge9/4$.
\end{lemma}
\begin{proof}
This is the first Coppersmith--Winograd construction \cite[Section~6]{CW} for the tensor $cw_2$; it
uses only the block support, which is that of $W$, and the fact that each block is a nondegenerate
pairing of rank two. For arbitrary invertible pairings the statement is due to Wang \cite{Wang}. We
include the short derivation in the form we need: by \cite[Lemma~5.1]{S2}, applied with the uniform law on the
three blocks (whose marginals determine it, so that the entropy term is $h(\tfrac13)$), for every
$\phi\in\Delta_{\C}$,
$\tfrac13\sum_{j=0}^2\log_2\phi(\sigma^jT)\ge h(\tfrac13)+\tfrac s3\log_22$, where each block has been
identified with a wire $B_i(2)$ by a change of basis on one of its two legs. Choosing $\phi$ with
$s=\omega$ and using (S2) for the three rotations, $\log_2\Rt(T)\ge h(\tfrac13)+\tfrac\omega3$, and
$2^{3h(1/3)}=27/4$.
\end{proof}

\begin{table}[t]\centering\small
\begin{tabular}{llll}\toprule
Stratum & support (besides the semisimple part) & face & weights $\lambda_1\,|\,\lambda_2\,|\,\lambda_3$\\\midrule
N01 & $012\ 021\ 102\ 111\ 120\ 200$ & chain $012\ 021\ 102\ 200$ & $010\,|\,010\,|\,110$\\
N02 & $012\ 021\ 102\ 110\ 111\ 200$ & chain $012\ 021\ 102\ 200$ & $010\,|\,010\,|\,110$\\
N03 & $002\ 011\ 020\ 101\ 112\ 200$ & chain $011\ 020\ 112\ 200$ & $000\,|\,101\,|\,011$\\
N04 & $002\ 011\ 101\ 110\ 220$ & chain $002\ 011\ 110\ 220$ & $000\,|\,100\,|\,110$\\
N05 & $002\ 020\ 021\ 110\ 201$ & chain $002\ 020\ 110\ 201$ & $000\,|\,011\,|\,011$\\
N06 & $002\ 011\ 101\ 120\ 210$ & chain $002\ 011\ 120\ 210$ & $000\,|\,100\,|\,110$\\
N07 & $002\ 011\ 020\ 101\ 210$ & chain $002\ 020\ 101\ 210$ & $000\,|\,011\,|\,011$\\
N11 & $002\ 020\ 101\ 210$ & chain (all) & $000\,|\,000\,|\,000$\\
M31 & $\sU$;\ $012\ 021\ 102\ 120$ & star $000\ 111\ 222\ 012$ & $220\,|\,102\,|\,011$\\
M32 & $\sU$;\ $012\ 021\ 102$ & star $000\ 111\ 222\ 012$ & $100\,|\,201\,|\,032$\\
M34 & $\sU$;\ $012\ 021$ & star $000\ 111\ 222\ 012$ & $100\,|\,001\,|\,010$\\
M35 & $\sU$;\ $012\ 120$ & star $000\ 111\ 222\ 012$ & $000\,|\,011\,|\,100$\\
M37 & $\sU$;\ $012$ & star (all) & $000\,|\,000\,|\,000$\\
S2 & $\sU,\sV$ & six words $\sU\cup\sV$ (all) & $000\,|\,000\,|\,000$\\
M21 & $\sU,\sV$;\ $021\ 102$ & six words $\sU\cup\sV$ & $110\,|\,101\,|\,011$\\
M22 & $\sU,\sV$;\ $021$ & six words $\sU\cup\sV$ & $100\,|\,001\,|\,010$\\
S4 & $\sV,\sW$ & six words $\sV\cup\sW$ (all) & $000\,|\,000\,|\,000$\\
M41 & $\sV,\sW$;\ $002\ 020\ 111\ 200$ & six words $\sV\cup\sW$ & $320\,|\,320\,|\,320$\\
M42 & $\sV,\sW$;\ $002\ 011\ 020\ 101\ 110\ 200$ & six words $\sV\cup\sW$ & $210\,|\,210\,|\,210$\\
M43 & $\sV,\sW$;\ $000\ 111$ & six words $\sV\cup\sW$ & $110\,|\,110\,|\,110$\\
M44 & $\sV,\sW$;\ $001\ 010\ 100$ & six words $\sV\cup\sW$ & $100\,|\,100\,|\,100$\\
M45 & $\sV,\sW$;\ $000$ & six words $\sV\cup\sW$ & $100\,|\,100\,|\,100$\\\bottomrule
\end{tabular}
\caption{For each stratum of border rank at least four other than S1: a face and weights realising
it. A weight string $\lambda_i(0)\lambda_i(1)\lambda_i(2)$ lists the weights of the labels of leg $i$. The
face is the set of words of the support of minimal total weight (checked exactly by
\texttt{certify.py}).}\label{tab:faces}
\end{table}

\begin{lemma}\label{lem:faces}
Every tensor in one of the strata of Table~\ref{tab:faces} degenerates to $U_2$ (rows N), to $M$
(rows M31--M37), or to a tensor as in Lemma~\ref{lem:six} (the remaining rows), after a permutation
of the legs.
\end{lemma}
\begin{proof}
The support of every member of a stratum is the listed one (the parameters are nonzero and there is
no cancellation). For each row the weights of the table attain their minimum on the support exactly
on the listed face; this is a finite verification, done in \texttt{certify.py} and easily repeated by
hand. For the chain and star faces apply Lemma~\ref{lem:norm}. The faces $\sU\cup\sV$ and $\sV\cup\sW$:
in $\sV\cup\sW$, the set of all words with three distinct letters, the words with first letter $0$
are $012,021$, i.e.\ $e_0\otimes(t\,e_1\otimes e_2+t'e_2\otimes e_1)$ with $tt'\ne0$, a nondegenerate
pairing on the spans of $e_1,e_2$; likewise for the words with second letter $0$ and with third
letter $0$, and these three groups exhaust the six words; this is the shape of
Lemma~\ref{lem:six}. For $\sU\cup\sV$, relabel leg two by $j\mapsto j+1$ and leg three by $k\mapsto k+2$
modulo $3$: this sends $iii\mapsto(i,i+1,i+2)\in\sV$ and $(i,i+1,i+2)\mapsto(i,i+2,i+1)\in\sW$.
Hence $\sU\cup\sV$ is carried to $\sV\cup\sW$.
\end{proof}

\subsection{The generic stratum}
\begin{lemma}\label{lem:S1}
Let $a,b,d\in\C$ with $abd\ne0$ and not $a^3=b^3=d^3$. Then $T=a\sU+b\sV+d\sW$ degenerates to $U_2$ (up to
a permutation of the legs). In particular this holds on the whole stratum $\mathrm{S1}$.
\end{lemma}
\begin{proof}
Let $f(x,y,z)=\sum t_{ijk}x_iy_jz_k$ be the trilinear form of $T$: $t_{iii}=a$, $t_{ijk}=b$ for
$ijk\in\sV$, $t_{ijk}=d$ for $ijk\in\sW$. Put $\varsigma=a^3+b^3+d^3$ and
\[
 A=2a^3-b^3-d^3,\qquad B=a^3-2b^3+d^3,\qquad C=a^3+b^3-2d^3,\qquad A=B+C .
\]
Define vectors (coordinates in the standard bases)
\begin{align*}
 u_0&=(0,1,-1), & u_1&=(3abd,-\varsigma,0), & u_2&=(0,1,0),\\
 v_0&=(a,b,d), & v_1&=(-adB,\,-bdA,\,0), & &\\
 w_0&=(a,d,b), & w_1&=(-abC,\,-bdA,\,0). & &
\end{align*}
\emph{Claims.} (i) $f(u_0,y,z)=y^{\mathsf T}N z$ with
$N=\begin{pmatrix}0&-b&d\\-d&a&0\\b&0&-a\end{pmatrix}$, and $v_0^{\mathsf T}N=0$, $Nw_0=0$. (Direct:
$v_0^{\mathsf T}N=(-bd+db,\,-ab+ba,\,ad-da)$, $Nw_0=(-bd+db,\,-da+ad,\,ba-ab)$.) So
$f(u_0,v_0,\cdot)=0=f(u_0,\cdot,w_0)$.
(ii) $f(x,v_0,w_0)=\varsigma x_0+3abd(x_1+x_2)$; it vanishes at $u_0$ and $u_1$ and equals $3abd\ne0$ at
$u_2$.
(iii) $f(u_1,v_0,z)=bdA\,z_0-abC\,z_1-adB\,z_2=:g(z)$ and
$f(u_1,y,w_0)=bdA\,y_0-adB\,y_1-abC\,y_2=:g'(y)$; one checks $g(w_0)=abd(A-C-B)=0$,
$g(w_1)=0$, $g'(v_0)=0$, $g'(v_1)=0$.
(iv) $f(u_0,v_1,w_1)=v_1^{\mathsf T}Nw_1=ab^2d^2A\,(A-B-C)=0$. (Only the upper left $2\times2$ block of
$N$ enters: $v_1^{\mathsf T}Nw_1=(-adB)(-b)(-bdA)+(-bdA)\bigl((-d)(-abC)+a(-bdA)\bigr)
=-ab^2d^2AB-ab^2d^2AC+ab^2d^2A^2$.)
The identities (ii), (iii) are expansions of $f$; all four are verified exactly at eleven rational
parameter triples in \texttt{s1\_degeneration.py}.

\emph{Bases.} If $A=B=0$ or $A=C=0$ then $a^3=b^3=d^3$; so under our hypothesis $v_1\ne0$,
$w_1\ne0$, $g\not\equiv0$, $g'\not\equiv0$. Since the third coordinates of $v_1,w_1$ vanish and those
of $v_0,w_0$ do not, $v_0,v_1$ are independent and so are $w_0,w_1$; by (iii) they span $\ker g'$
and $\ker g$ respectively. Choose $v_2\notin\ker g'$ and $w_2\notin\ker g$. Then $(u_i)$, $(v_j)$,
$(w_k)$ are bases ($\det(u_0,u_1,u_2)=\pm3abd$), and $T$ is isomorphic to the tensor $T'$ with
coefficients $T'_{ijk}=f(u_i,v_j,w_k)$.

\emph{Vanishing.} By (i), $T'_{00k}=T'_{0j0}=0$; by (iv), $T'_{011}=0$; by (ii), $T'_{100}=0$; by (iii),
$T'_{101}=g(w_1)=0$ and $T'_{110}=g'(v_1)=0$. So $T'$ vanishes on the nine words
\begin{equation}\label{eq:nine}
 000,\ 001,\ 002,\ 010,\ 020,\ 011,\ 100,\ 101,\ 110 .
\end{equation}
\emph{Nonvanishing.} $T'_{200}=3abd\ne0$ by (ii); $T'_{102}=g(w_2)\ne0$. The matrix $N$ has rank two
(its minor on rows $2,3$ and columns $1,2$ is $-ab$), with left kernel $\langle v_0\rangle$ and right
kernel $\langle w_0\rangle$. The linear form $z\mapsto f(u_0,v_1,z)=v_1^{\mathsf T}Nz$ is nonzero because
$v_1\notin\langle v_0\rangle$, and it vanishes at $w_0$ and $w_1$; so it does not vanish at $w_2$:
$T'_{012}\ne0$. Symmetrically $y\mapsto f(u_0,y,w_1)$ is nonzero and vanishes at $v_0,v_1$, so
$T'_{021}\ne0$.

\emph{Degeneration.} Take the weights $\lambda_1=(-3,1,6)$, $\lambda_2=(-3,1,3)$, $\lambda_3=(-2,1,3)$
on the new bases. The words of total weight less than $1$ are exactly the nine words
\eqref{eq:nine}; the words of weight exactly $1$ are $012,021,102,200$; all others have weight at
least $2$ (a check of $27$ sums, also in \texttt{s1\_degeneration.py}). Hence
$T'\unrhd T'_{012}\,012+T'_{021}\,021+T'_{102}\,102+T'_{200}\,200$ with four nonzero coefficients. The
coincidences of indices among these four words are: on leg one, $012$ and $021$ (index $0$); on leg
two, $102$ and $200$ (index $0$); on leg three, $012$ and $102$ (index $2$); and no others.
So the four words form the chain $021-012-102-200$, and Lemma~\ref{lem:norm} applies.
\end{proof}

\begin{remark}
The point $[u_0]$ is an inflection point of the cubic $\det(\sum_ix_iN_i)=0$ attached to $T$, and
$\langle u_0,u_1\rangle$ is its tangent line; the nine vanishing conditions say that $T'$ lies in the
nonnegative part of the grading whose degree-zero part is spanned by the six words of the largest
nilpotent orbit N01. An argument without computation is also available: the orbit of $T$ under
$\mathrm{GL}_3^{\times3}$ is affine of dimension $25$, so its boundary has pure dimension $24$ and
consists of nilpotent tensors, and N01 is the only nilpotent orbit of dimension $24$ (the other
concise nilpotent orbits have dimension at most $23$, and the non-concise tensors form a set of
dimension at most $20$). We prefer the explicit degeneration.
\end{remark}

\subsection{Proof of the classification}
(1) If $\bR(T)\le3$ then $R(T^{\otimes n})\le\bR(T)^{n}\,2^{o(n)}$, so $\Rt(T)\le3$ (border rank bounds
asymptotic rank, a theorem of Bini; see \cite[Chapter~15]{BCS}).

(2) Let $\bR(T)\ge4$. Then $T$ is concise, because a tensor of format $2\times3\times3$ has border
rank at most three (the generic rank of this format is three). By the classification, after an
isomorphism and a permutation of the legs $T$ lies in one of the strata other than S3, N08, N10, N14.
The asymptotic rank is invariant under isomorphism and permutations of the legs and monotone under
degeneration. By Lemmas~\ref{lem:faces} and \ref{lem:S1}, $T$ degenerates to $U_2$, to $M$, or to a
tensor as in Lemma~\ref{lem:six}. By Theorem~\ref{thm:U2}, the proof of Theorem~\ref{thm:star} and
Lemma~\ref{lem:six}, the asymptotic rank is then at least $(2+2^{3/\omega})^{\omega/3}$, $\mu(\omega)$ or
$(\tfrac{27}4 2^{\omega})^{1/3}=3\cdot2^{(\omega-2)/3}$ respectively. The first exceeds $3$ because
$\omega>\omega_0$, the other two because $\omega>2$.

The consequences: for concise $T$, $\Rt(T)\ge3$ by the flattening bound, and $\bR(T)\ge 3$; so
$\Rt(T)=3$ iff $\bR(T)=3$. The set $\{\bR\le3\}$ is by definition the third secant variety.
\qed

\begin{proof}[Proof of Corollary~\ref{cor:gap}]
The three bounds are nondecreasing in $\omega$ (Corollary~\ref{cor:rank}), and at $\omega=9/4$ they
are $3.0998\ldots$, at least $3.1497$ and $3.178\ldots$
\end{proof}

\begin{remark}
(1) The proof of part (2) does not use the border-rank lower bounds of \cite{S2} for the strata of
border rank at least four; it uses only that the strata cover the concise tensors and that the four
remaining strata have border rank three. (2) By monotonicity of spectral points under
degeneration, the pointwise bounds of Theorems~\ref{thm:U2} and~\ref{thm:star} hold on the
corresponding strata: if $\omega\le9/4$, every tensor of the strata N01--N07, N11 and S1 has
matrix-multiplication rate at least $13/18$, and every tensor of M31--M37 has rate at least $0.7356$.
This improves the lower bounds of the catalogue in \cite{S2} for these strata (which ranged from
$0.633$ to $0.705$).
\end{remark}

\section{Verification}
The directory \texttt{cert/} contains the scripts and their saved outputs.
\begin{itemize}
\item \texttt{verify\_structures.py} (pure Python): exhaustive check of (H1) and (H2) for all faces of
the chain and the star; output \texttt{verify\_structures.out}, witnesses in
\texttt{structures\_cert.json}.
\item \texttt{certify.py} (python-flint, 200-bit ball arithmetic and exact integer linear algebra):
the constants $3.09986\ldots$, the bracket for $\omega_0$, the star bound $3.1497$ and the ratio
$0.7356$, the bound $3.178$; for every row of Table~\ref{tab:faces} the face and the weights; the
incidence ranks; the orbit dimensions quoted in the remark after Lemma~\ref{lem:S1}; and the
identification of the support of N11 with that of \eqref{eq:U2}.
\item \texttt{s1\_degeneration.py} (pure Python, exact rationals): the identities and the weight
bookkeeping of Lemma~\ref{lem:S1} at eleven parameter triples.
\item \texttt{sanity\_*.py} (floating point, not part of any proof): consistency tests of
Theorem~\ref{thm:main-intro} against independent upper bounds, namely the bounds of the proof of
Theorem~\ref{thm:U2}, the bounds $E_{k,h,l}$ of \cite{INC} for $k\le10$, the price of full matrix
multiplication for block upper triangular products, and the exact asymptotic ranks of unbalanced
formats from \cite[Theorem~A]{T} (itself conditional on the preprints it names and computer-assisted).
No violation was found.
\end{itemize}
The proofs of Theorems~\ref{thm:main}, \ref{thm:U2} and of Lemma~\ref{lem:S1} do not depend on the
scripts, except for the decimal evaluation of the closed forms.

\section*{Acknowledgment}
The author used AI tools to perform computations and help draft the paper.

\end{document}